\documentclass[11pt,reqno,oneside]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,mathtools}
\usepackage[letterpaper,textwidth=6.16in,textheight=9.03in,centering,
            headheight=14pt,headsep=17pt]{geometry}
\usepackage[expansion=false]{microtype}
\usepackage{tikz}
\definecolor{ink}{RGB}{23,64,88}
\definecolor{wall}{RGB}{155,75,32}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,
  bookmarksnumbered=true,
  pdftitle={The scalar Aviles-Giga Gamma-limit in dimensions three and higher},
  pdfauthor={Peiwei Wu and Qian Peng}]{hyperref}
\usepackage{iftex}
\ifPDFTeX
  \input{glyphtounicode}
\fi
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{remark}
\newtheorem*{remark}{Remark}
\newcommand{\R}{\mathbb R}
\newcommand{\HH}{\mathcal H}
\newcommand{\Sp}{\mathbb S}
\newcommand{\eps}{\varepsilon}
\newcommand{\rest}{\mathbin{\vrule height 1.35ex width .07ex depth 0pt
  \vrule height .07ex width .68ex depth 0pt}}
\newcommand{\one}{\mathbf 1}
\newcommand{\loc}{\mathrm{loc}}
\newcommand{\E}{\mathcal E}
\newcommand{\K}{\mathcal K}
\newcommand{\BV}{\mathrm{BV}}
\newcommand{\glim}{\mathop{\Gamma\text{-}\lim}\limits_{\eps\downarrow0}}
\newcommand{\doi}[2]{\href{https://doi.org/#1}{\emph{#2}}}
\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\dist}{dist}
\DeclareMathOperator{\Div}{div}
\DeclareMathOperator{\arsinh}{arsinh}
\DeclareMathOperator{\avg}{avg}
\allowdisplaybreaks[1]
\makeatletter
\let\originaladminfootnotes\@adminfootnotes
\renewcommand{\@adminfootnotes}{\begingroup\let\@date\@empty\originaladminfootnotes\endgroup}
\renewcommand{\@settitle}{\vspace*{-1.5em}\begin{center}\LARGE\bfseries\@title\end{center}}
\renewcommand{\@setauthors}{%
  \begingroup\centering\normalsize\author@andify\authors\authors\textsuperscript{*}\par
  \smallskip\small\@date\par\medskip\endgroup}
\makeatother

\title[The Aviles--Giga limit in dimensions three and higher]{The scalar Aviles--Giga $\Gamma$-limit\\[3pt] in dimensions three and higher}
\author[P. Wu]{Peiwei Wu}
\author[Q. Peng]{Qian Peng}
\thanks{\textsuperscript{*}Corresponding author. \href{mailto:qianpeng@student.unimelb.edu.au}{qianpeng@student.unimelb.edu.au}.}
\date{December 26, 2026}

\begin{document}
\begin{abstract}
On every bounded Lipschitz domain in dimension $d\ge3$, the strong
$W^{1,1}$ $\Gamma$-limit of the scalar Aviles--Giga energy with free
boundary is zero if $|Du|=1$ a.e.\ and infinite otherwise.
The clamp $v=0$, $\partial_\nu v=-1$ is admissible exactly when the
outward unit normal belongs to $H^{1/2}$. In that case the limit retains
only the scalar boundary condition. Under strong $L^1$ convergence of
potentials the constraint becomes $|Du|\le1$, and gradients can lose
compactness even at vanishing energy. We remove jumps of arbitrary angle
by inserting tilted radial profiles into the given potential. Averaging
the joining levels controls the squared jumps, and a summable estimate
on boundary strips permits smoothing with both traces fixed.
\end{abstract}
\maketitle
\vspace{-.7em}

\section{The two limits}\label{sec:results}

Consider the fold $u(x)=|x_d|$. A smooth transition depending only on
$x_d$ must pass through a zero of the gradient. In three dimensions a unit
gradient can turn in the two directions along the fold. Our radial construction introduces
an axial singularity and two interfaces. We show how to make their total cost
arbitrarily small, first for a fold of any angle and then for every solution
of the eikonal equation.

Let $\Omega\subset\R^d$ be a bounded Lipschitz domain, $d\ge3$, and put
$k=d-1$. Write $\nu$ for the outward unit normal. On $W^{1,1}(\Omega)$
we consider
\[
 I_\eps(v)=\int_\Omega e_\eps(v)\,dx,\qquad
 e_\eps(v)=\frac12\left(\eps |D^2v|^2+
                         \frac{(1-|Dv|^2)^2}{\eps}\right)
\]
for $v\in W^{2,2}(\Omega)$ with finite integral. We use the Frobenius norm.
The finiteness clause matters in dimensions above four. The clamped
functional $I_\eps^D$ requires in addition the Sobolev traces
\[
             \Tr v=0,\qquad (\Tr Dv)\cdot\nu=-1 .
\]
Both functionals take the value $+\infty$ outside their domains. There is
no sign condition on $v$. We write $\iota_S$ for the functional equal to
zero on $S$ and $+\infty$ elsewhere. Let
\[
 \E=\{u\in W^{1,1}(\Omega): |Du|=1\ \text{a.e.}\},\qquad
 \E_0=\{u\in\E:\Tr u=0\}.
\]
We define $H^{1/2}$ by the Slobodeckij seminorm in Lipschitz charts.

\begin{theorem}[Free and clamped limits]\label{thm:main}
In the strong topology of $W^{1,1}(\Omega)$,
\begin{equation}\label{limits}
\begin{aligned}
 \glim I_\eps&=\iota_{\E},\\
 \glim I_\eps^D&=
 \begin{cases}
 \iota_{\E_0},&\nu\in H^{1/2}(\partial\Omega;\R^d),\\
 +\infty\ \text{everywhere},&\text{otherwise}.
 \end{cases}
\end{aligned}
\end{equation}
If the normal fails the stated condition, the clamped class is empty
for every $\eps>0$. Otherwise $Du$ need not have a boundary trace.
\end{theorem}

For $P\in\BV_{\loc}$ write $J_P$ for the approximate jump set, $P^\pm$
for its one-sided values, $[P]=P^+-P^-$ and $\nu_P$ for a corresponding
unit normal. For $u\in\E$ with $Du\in\BV(\Omega;\R^d)$, the two
one-dimensional benchmarks are
\[
 \mathcal J(u)=\frac16\int_{J_{Du}} |[Du]|^3\,d\HH^k
 \quad\text{for }I_\eps,\qquad
 2\mathcal J(u)=\frac13\int_{J_{Du}} |[Du]|^3\,d\HH^k
 \quad\text{for }2I_\eps .
\]
Set $\mathcal J=+\infty$ off this class. Indeed, fixing a tangential slope of
length $b<1$ leaves two normal slopes $\pm a$, where $a^2=1-b^2$. A
locally absolutely continuous profile $s$ with limits $-a,a$ at
$-\infty,+\infty$ pays per unit area at least
\[
 \frac12\int_{\R}\left(\eps |s'|^2+\eps^{-1}(a^2-s^2)^2\right)dt
 \ \ge\ \int_{-a}^a (a^2-\tau^2)\,d\tau=\frac{4a^3}{3}
 =\frac{(2a)^3}{6}.
\]
Indeed the integrand dominates the derivative of $a^2s-s^3/3$.
The increasing profile $s(t)=a\tanh(at/\eps)$ attains equality.
For $|x_d|$ on the unit ball the two predictions are thus $4\omega_k/3$
and $8\omega_k/3$, where $\omega_k=|B_1^k|$. The actual free limit is
zero for either normalization.

\begin{corollary}[Relaxation and the topology of potentials]\label{cor:top}
The strong $W^{1,1}$ lower semicontinuous envelope of $\mathcal J$ is
$\iota_{\E}$. On $L^1(\Omega)$ with its strong topology the two limits in
\eqref{limits} hold with $\E,\E_0$ replaced by
\[
 \K=\{u\in W^{1,1}(\Omega):|Du|\le1\ \text{a.e.}\},\qquad
 \K_0=\{u\in\K:\Tr u=0\}.
\]
In particular, there are families tending to zero in $L^1$ with energy
tending to zero and with no strongly convergent subsequence of gradients
in $L^1$. This holds also with the clamp whenever it is admissible.
\end{corollary}

\subsection{The dimensional dichotomy}
The scalar problem goes back to Aviles and Giga \cite{AG}. Together with
Peng and Wu \cite[Theorems~1 and~2]{PW}, Theorem~\ref{thm:main} gives the
complete dimensional dichotomy for the free and exactly clamped problems
on bounded Lipschitz domains in $d\ge2$ in strong $W^{1,1}$. To compare
the formulas, divide the energies in \cite{PW} by two.

In the plane, by \cite{PW}, the free limit is the relaxation $\overline{\mathcal J}$
of $\mathcal J$. It is finite precisely for eikonal potentials whose
two entropy productions in \cite[eq.~(3)]{PW} form a finite vector
measure. On this class $\overline{\mathcal J}$ equals the cubic
jump integral with coefficient $1/6$, even when the gradient lies
outside BV. With the clamp and $\nu\in H^{1/2}$, a zero-trace
state of finite free energy pays an additional
$4/3$ per unit length where the interior gradient trace is $+\nu$.
In dimensions $d\ge3$ both the interior and orientation costs vanish
whenever the clamp is admissible.
For example, $u(x)=|x|-1$ on $B_1$ has outward gradient trace and pays
the full boundary price in the plane. Its clamped value is zero in every
higher dimension. The proof of \eqref{limits} uses no planar density or
concentration theorem.

Even the existence of a one-sided gradient trace can fail. On $B_1$
put $\delta=1-|x|$ and let
\[
 u(x)=\int_0^{\delta(x)}m(s)\,ds,\qquad
 m(s)=(-1)^j\quad(2^{-j-1}<s<2^{-j},\ j\ge0).
\]
Then $u\in\E_0$. The gradient belongs to $\BV_{\loc}$ but has infinite
global variation because the jumps have size two on spheres of radii
$1-2^{-j}$, $j\ge1$. For $x_0\in\partial B_1$, $r=2^{-j}$ and $|y|<1$,
we have $\delta(x_0+ry)/r=-x_0\cdot y+O(r)$. In the two slabs
\[
 9/16<-x_0\cdot y<3/4,\qquad 5/16<-x_0\cdot y<3/8
\]
the signs of $m$ are opposite for all large $j$. Both slabs have fixed
positive volume and $D\delta(x_0+ry)$ approaches $-x_0$ uniformly there.
Thus $Du$ has no one-sided approximate or $L^1$ mean trace at any boundary
point. Its clamped cost is still zero.

\subsection{Earlier results and the proof strategy}
De Lellis \cite[Theorem~1.2, Corollary~1.3 and p.~288]{DL} disproved the
one-dimensional ansatz in dimension three. His cylindrical construction
strictly reduces the price of the reversal and extends to higher dimensions
by taking products. For small angle $\phi$ its
ratio to the original cubic price is $\cos^3(2\phi)+2\sin^2\phi$, which
tends to one as $\phi\downarrow0$. A strict decrease at a reversal leaves
open how to eliminate the residual interfaces at other angles. Here
we drive the cost to zero at every angle and obtain recovery for all
eikonal potentials, including those whose gradients have infinite variation.
Novack and Yan \cite[Section~2.2]{NY} identified compactness and
the form of the higher-dimensional limit as open questions
(\href{https://cvgmt.sns.it/media/doc/paper/5546/Smectic3d-Revised.pdf\#page=8}{p.~8 of the authors' manuscript}). Their
three-dimensional smectic energy has a parabolic compression well and
transverse Laplacian bending. Its compactness theorem has additional
hypotheses.

Conti and De Lellis \cite[Theorem~1 and Remark~3]{CDL} proved a planar
BV upper bound on $C^2$ domains and discussed its extension.
Poliakovsky \cite[Corollary~1.1(i)--(ii)]{P07} constructed sequences attaining the
cubic price on bounded $C^2$ domains in all dimensions, preserving the
clamp when the BV target already has the prescribed traces. Such upper
bounds leave room for a smaller relaxation. The multidimensional cell
bounds of \cite{P1,P2} distinguish periodic competitors from an abstract
lower cost for BV limits. The identification for unconstrained fields in
\cite{P2} does not remove the requirement that our field be a gradient.
For related energies with nonlocal terms see \cite{P3}.

We give the full argument, starting with the ingredients of our
smooth-domain construction for free boundaries. These are a radial
profile, a change of coordinates on its graph, interpolation on
simplices and BV smoothing. To preserve boundary data we need to
modify the \emph{actual} gradient near an approximate jump.
The surrounding potential agrees with a tilted fold only to first order.
We take maxima with shifted comparison functions and average the shifts.
This removes most of the old jump while controlling the new interfaces by
the integral of the \emph{squared} jump. The modification has compact
support, so it preserves an entire neighborhood of the boundary.

For the free problem, a construction by inward translations makes the
simplex argument available on a Lipschitz domain. For the clamp, we adapt
the boundary lift, dyadic strips and final interpolation with a fixed lift
from \cite[Sections~26, 33 and~34]{PW}. The new estimate compares the
distance gradient to a single normal on each small column. It bounds both
squared jumps and squared translation increments divided by the translation
scale. Summability allows the distance collar to become arbitrarily thin.
Sections~\ref{sec:entropy}--\ref{sec:topology} discuss fluxes, explicit distance
singularities and the loss of compactness.

\subsection{Lower bound}
If $I_\eps(v_\eps)\le M$, then
$\|1-|Dv_\eps|^2\|_2^2\le2M\eps$. Along a strongly $W^{1,1}$ convergent
sequence this forces $|Du|=1$ a.e. The scalar trace is continuous from
$W^{1,1}(\Omega)$ to $L^1(\partial\Omega)$, so in the clamped case
$\Tr u=0$. Applying this argument to a bounded subsequence whenever the
lower limit is finite proves the lower bounds by nonnegativity, subject
to the trace obstruction proved in Section~\ref{sec:lift}.

\section{Local removal of jumps}\label{sec:replace}

For a locally Lipschitz potential $w$ on an open set $U$ with
$|Dw|=1$ a.e. and $P=Dw\in\BV_{\loc}(U;\R^d)$ put
\[
           \mu_w=|[P]|^2\,\HH^k\rest J_P .
\]
This measure is locally finite since $\mu_w\le2|DP|$. The power two
is useful for two reasons. It dominates the cubic integrand up to a
constant, and it is exactly the power that occurs when estimating both
terms of the diffuse energy by translation differences. We use the BV
structure, chain rule, slicing and coarea theorems and differentiation
of rectifiable measures as in \cite{AFP}.

\subsection{A reversal on the ball}\label{sub:reversal}
First take $x=(y,t)\in\R^k\times\R$ and $w=|t|$.
For $0<\eta<1/8$ pack the disk $B_2^k$ with finitely many disjoint
balls $B_{R_i}^k(c_i)$ of radii at most $\eta^2$, leaving measure at
most $\eta$ uncovered. This follows by Vitali covering with balls
compactly contained in the disk and finite truncation. In the cylinder
over each ball set
\[
 q=R_i-|y-c_i|,\qquad s=\eta R_i,\qquad
 w_\eta(y,t)=\max\big\{|t|,\sqrt{q^2+t^2}-s\big\}.
\]
Keep $|t|$ elsewhere. The new branch wins precisely where
\[
       q>s,\qquad |t|<\frac{q^2-s^2}{2s}\le\frac{R_i}{2\eta}\le\frac\eta2.
\]
In particular the potential is unchanged near each cylinder side.
Both branches have unit gradient a.e. The value change is at most
$\eta^2$ and the change of gradient is bounded by two in a slab of
vanishing volume in $B_2$. Thus $w_\eta\to |t|$ strongly in $W^{1,1}(B_2)$.

For a fixed packing the gradient is locally BV. In the curved region,
away from the axis, the Hessian is bounded by
$C(s^{-1}+|y-c_i|^{-1})$. Its local integrability follows from
$\int_0^{R_i}r^{k-2}\,dr<\infty$. Excising a tube of radius $\lambda$
around the axis contributes $O(\lambda^{k-1})$ on bounded height intervals.
Since $k\ge2$, this leaves no derivative on the axis. Square integrability
of the sharp Hessian is unnecessary here.

Figure~\ref{fig:cell} shows the interfaces in one cylinder.
The remaining flat interface in $B_2$ has area at most
$\eta+C_k\eta\sum_i R_i^k$ by the annulus estimate
$1-(1-\eta)^k\le k\eta$. On either graph
$t=\pm(q^2-s^2)/(2s)$ with $q>s$, the squared jump and area factor are
\[
 2\left(1-\frac{|t|}{\sqrt{q^2+t^2}}\right)
 =\frac{4s^2}{q^2+s^2},\qquad \frac{\sqrt{q^2+s^2}}s .
\]
Their product is small for $q\gg s$. The two graphs together contribute
at most
\[
 8|\Sp^{k-1}| R_i^{k-1}\int_s^{R_i}\frac{s}{\sqrt{q^2+s^2}}\,dq
 \ \le\ C_k R_i^k\eta(1+|\log\eta|).
\]
The rims are $\HH^k$-null. Since $\sum_i R_i^k\le2^k$, it follows that
$\mu_{w_\eta}(B_2)\to0$. The interior smoothing estimate
\eqref{smooth} below, applied on $\overline B_1$, now gives zero diffuse
cost by taking the smoothing scale to zero first.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[font=\small,>=stealth]
  \begin{scope}[x=1.65cm,y=1.65cm]
    \fill[wall!22] (0,0) circle[radius=1];
    \draw[thin] (0,0) circle[radius=1];
    \filldraw[fill=ink!9,draw=ink,thick] (0,0) circle[radius=.9];
    \fill (0,0) circle[radius=1.3pt] node[below left] {$c_i$};
    \draw[<->] (0,0) -- (.9,0) node[midway,above] {$R_i{-}s$};
    \draw[wall] (130:.95) -- (-1.04,.91) node[left] {$s$};
    \node at (0,-1.28) {Base at $t=0$};
  \end{scope}
  \begin{scope}[shift={(3.55cm,0)},x=6.1cm,y=.30cm]
    \path[fill=ink!9] (0,4.95) .. controls (.3,1.95) and (.6,.3) .. (.9,0)
                             .. controls (.6,-.3) and (.3,-1.95) .. (0,-4.95) -- cycle;
    \draw[ink,very thick] (0,4.95) .. controls (.3,1.95) and (.6,.3) .. (.9,0)
                                  .. controls (.6,-.3) and (.3,-1.95) .. (0,-4.95);
    \draw[->] (0,-5.25) -- (0,5.95) node[left] {$t$};
    \draw[->,gray] (0,0) -- (1.13,0) node[above,black] {$r$};
    \draw[dashed,gray] (1,-5.15) -- (1,5.15);
    \draw[wall,line width=1.8pt] (.9,0) -- (1,0);
    \node[above,wall] at (.95,.05) {$s$};
    \node[below left] at (.9,-.1) {$R_i{-}s$};
    \node[below right] at (1,-.1) {$R_i$};
    \node[fill=ink!9,inner sep=1pt] at (.235,0) {$\sqrt{q^2+t^2}-s$};
    \node at (.6,3.4) {$|t|$};
    \node at (.6,-3.4) {$|t|$};
    \node at (.5,-7.04) {Radial section, $r=|y-c_i|$};
  \end{scope}
\end{tikzpicture}
\caption{One cylinder in dimension three with $s=R_i/10$.
The flat jump survives in an annulus of width $s$. The two parabolas
generate the new interfaces by rotation around the $t$-axis.
The radial and vertical scales differ.}\label{fig:cell}
\end{figure}

In the plane the axis itself would be a jump line. For a base interval
of radius $R$, its squared jump is $4R^2/(R^2+t^2)$ on
$|t|<R(1-\eta^2)/(2\eta)$. Dividing its integral by the old mass $8R$
gives $\arctan((1-\eta^2)/(2\eta))\to\pi/2$. This is where the
second tangential direction enters.

\subsection{A replacement inside the given field}
For a general jump the two slopes can have a common tangential component.
Moreover, even if the jump is nearly flat, the potential need not agree
with an affine fold on the boundary of any ball. We tilt the radial profile by mixing one base coordinate with
the value of the potential. This preserves the eikonal equation and
turns the model reversal into the desired fold. Varying the height
of the tilted profile then lets us join it to the original field.

\begin{lemma}[Interior replacement]\label{lem:replacement}
Let $w$ be as above and $\mu_w(U)<\infty$. For every $\sigma>0$
there exists a locally Lipschitz $z$ with $|Dz|=1$ a.e. and
$Dz\in\BV_{\loc}(U;\R^d)$ such that
\begin{equation}\label{replace}
 \begin{gathered}
 z=w\ \text{outside a compact subset of }U,\qquad \mu_z(U)<\sigma,\\
 \|z-w\|_{L^\infty(U)}+\|Dz-Dw\|_{L^1(U)}<\sigma .
 \end{gathered}
\end{equation}
\end{lemma}

\begin{proof}
\emph{The limiting fold.}
At $\mu_w$-almost every $x_0\in J_P$ we may rotate coordinates and
change the sign of $w$ so that on $B=B_1^d$, with $X=(X',t)$,
\begin{equation}\label{blowup}
 w_\rho(X)=\frac{w(x_0+\rho X)-w(x_0)}{\rho}
 \longrightarrow U_0(X)=bX_1+a|t|
\end{equation}
uniformly and strongly in $W^{1,1}$. Here $a>0$, $b\ge0$ and
$a^2+b^2=1$. Indeed the jump matrix $[P]\otimes\nu_P$ is symmetric,
as $DP$ is a distributional Hessian. The tangential components therefore
agree and the two unit traces have opposite normal components.
The approximate jump implies $L^1$ convergence of the bounded gradients.
The potentials are equi-Lipschitz on $\overline B$ and pinned at zero,
so every uniform limit is $U_0$. Rectifiable differentiation of the
weighted jump measure gives, on $\overline B$,
\begin{equation}\label{tangent}
 \mu_{w_\rho}\ \stackrel{*}{\rightharpoonup}\
 4a^2\,\HH^k\rest (B\cap\{t=0\}).
\end{equation}
Indeed $\mu_{w_\rho}(A)=\rho^{-k}\mu_w(x_0+\rho A)$ and the limiting
plane measure gives the sphere zero mass. We use radii for which
$\mu_w(\partial B_\rho(x_0))=0$, excluding at most countably many.

\medskip
\noindent\emph{Tilting the comparison.}
For a base ball $B_R^k(c)$ set
\[
 q=(R-|y-c|)_+,\quad f(y,t)=\sqrt{q^2+t^2},\quad g=f-|t| .
\]
The map $(y,t)\mapsto(q,t)$ is $1$-Lipschitz. Its norm $f$ is
$1$-Lipschitz and eikonal a.e., including outside the cylinder where
$f=|t|$. On $\{g>s\}$ for $s>0$, $Df$ is locally $W^{1,1}$ by the
axis estimate in Section~\ref{sub:reversal}, since $f>s$ there.
Change the first coordinate and the height of the graph simultaneously,
leaving $t$ fixed. Define $X=T(y,t)$ and $H$ by
\begin{equation}\label{tilt}
 X_1=\frac{y_1+bf}{a},\quad X_j=y_j\ (2\le j\le k),\qquad
 H(X)=\frac{f+by_1}{a}=bX_1+af .
\end{equation}
The first component on any first-coordinate line is increasing onto
$\R$ with secant slopes between $(1-b)/a$ and $(1+b)/a$. Its Lipschitz
dependence on the other coordinates and the lower slope bound give a
global Lipschitz inverse for $T$. For $p=Df$, the chain rule yields
\[
 \det DT=\frac{1+bp_1}{a},\qquad
 (DH)\circ T=\mathcal B(p)=
 \left(\frac{p_1+b}{1+bp_1},\frac{a(p_2,\ldots,p_d)}{1+bp_1}\right).
\]
Since $1-|\mathcal B(p)|^2=a^2(1-|p|^2)/(1+bp_1)^2$, the function $H$
is eikonal. The map $\mathcal B$ is Lipschitz on the closed unit ball
for fixed $b<1$. Composition with $T^{-1}$ now gives
$DH\in W^{1,1}_{\loc}$ on $\{H>U_0\}$. As
$\mathcal B(D|t|)=DU_0$ a.e., we have
\begin{equation}\label{gap}
       (H-U_0)\circ T=ag,\qquad
       |(DH-DU_0)\circ T|\le C_b|Dg|.
\end{equation}
Write $T_0$ for \eqref{tilt} with $|t|$ in place of $f$. If
$C=B_R^k(c)\times\R$, then
\[
 T_0^{-1}T(y,t)=(y+bg e_1,t),\qquad T(C)=T_0(C).
\]
Indeed $0\le g\le q$ and $b<1$, and the two bijections agree on the
complement of $C$. Thus the physical images of disjoint open cylinders
are disjoint even though their maps differ.

\medskip
\noindent\emph{Cost of the joining region.}
Averaging a joining height by coarea will introduce one more power of
the gradient difference. For $0<\eta<1/8$ we claim
\begin{equation}\label{gapcost}
 \int_{\{0<g<3\eta R\}}|Dg|^3\,dy\,dt
       \le C_k R^{k+1}\eta^2(1+|\log\eta|).
\end{equation}
At fixed $0<q<R$ on $t>0$, use $s=g$ as variable. Then
\[
 t=\frac{q^2-s^2}{2s},\qquad f=\frac{q^2+s^2}{2s},\qquad
 |Dg|^2=\frac{4s^2}{q^2+s^2},\qquad
 |Dg|^3\left|\frac{dt}{ds}\right|=\frac{4s}{\sqrt{q^2+s^2}} .
\]
The other half has the same integral and the radial weight is at most
$|\Sp^{k-1}|R^{k-1}$. Integrating first in $q$ from $s$ to $R$ gives
an upper bound $C_kR^{k-1}\int_0^{3\eta R}s\,\arsinh(R/s)\,ds$.
Substitution of $s=Ru$ and $\arsinh(1/u)\le\log(3/u)$ for $0<u<1$
prove \eqref{gapcost}, including the tails in $t$.

\medskip
\noindent\emph{Packing and removal of the old jumps.}
On $t=0$ the preimage under $T_0$ of the unit disk is an ellipsoid
$A$ of $k$-volume $a\omega_k$. Given $\zeta>0$, discard a boundary band
whose image has measure less than $\zeta$. Work in an open subset
compactly contained in $A$ and containing the remaining compact set.
Fix $\eta$ and take a finite disjoint packing by balls $B^k_{R_i}(c_i)$
in this open set. Vitali covering and truncation leave physical base
measure less than $2\zeta$ uncovered. We may impose any sufficiently
small upper bound on the radii. With the subscript $i$ indicating the
corresponding comparison, require
\[
                 \{H_i-U_0\ge a\eta R_i/2\}\Subset B .
\]
In fact, in the coordinates of $T_i$ this inequality implies
$q\ge\eta R_i/2$ and $|t|\le R_i/\eta$. By \eqref{tilt} the set is within
$C_b R_i/\eta$ of $T_0(c_i,0)$, where the available margin was fixed
before packing. Constants with subscript $b$ may also depend on $k$.

For $\lambda_i\in(a\eta R_i,2a\eta R_i)$ put
\[
 W=\max\{w_\rho,\max_i(H_i-\lambda_i)\},\quad
 D_i=H_i-w_\rho,\quad F_i=B\cap\{D_i>\lambda_i\}.
\]
The packing is finite. Choose $\rho$ so small that
$\|w_\rho-U_0\|_\infty<\min_i a\eta R_i/4$.
Then $\overline F_i$ lies in $\{H_i-U_0>3a\eta R_i/4\}$, compactly
inside $B$ and inside its own cylinder image. In particular $W=w_\rho$
near $\partial B$. Every allowed choice of heights replaces $w_\rho$
on the fixed open set
\[
                    O=\bigcup_i\{H_i-U_0>3a\eta R_i\}.
\]
In each physical base the part missed by $O$ lies in the $T_i$-image
of the annulus $0<q\le3\eta R_i$ in that base ball. It has measure at
most $C_b\eta R_i^k$ by the Lipschitz bound for $T_i$ on $t=0$.
Since $\sum_i R_i^k\le a$, the upper bound on the closed set
$\overline B\setminus O$ in \eqref{tangent} gives
\begin{equation}\label{missed}
 \limsup_{\rho\downarrow0}\mu_{w_\rho}(\overline B\setminus O)
                   \le 4a^2(2\zeta+C_b\eta).
\end{equation}

\medskip
\noindent\emph{The new interfaces.}
For almost every choice of levels, the sets $F_i$ have finite perimeter
by coarea. Write $P_\rho=Dw_\rho$. Locality of weak gradients gives
\[
       DW=P_\rho+\sum_i\one_{F_i}(DH_i-P_\rho)
       \quad\text{a.e.}
\]
Thus $|DW|=1$ a.e. and $DW$ is locally BV by the product rule, using a
cutoff near each $\overline F_i$ where $DH_i$ is locally $W^{1,1}$.
The exceptional set of non-Lebesgue points of either gradient has
volume zero. By coarea it meets almost every level of $D_i$ in an
$\HH^k$-null set. On these good levels the two traces at the reduced
boundary of $F_i$ are the respective Lebesgue values. At $\HH^k$-almost every point of the same level
where $F_i$ has density zero or one, the selected field has an
approximate limit by boundedness. The remaining
essential boundary is $\HH^k$-null. Off the levels only one branch is
active locally, and the new branch carries no jump in its active region.
Consequently
\[
 \mu_W(B)\le\mu_{w_\rho}(\overline B\setminus O)
       +\sum_i\int_{B\cap\{D_i=\lambda_i\}}
                    |DH_i-P_\rho|^2\,d\HH^k .
\]
In particular the old mass on $O$ has disappeared.

The average of the $i$th interface integral over its allowed levels is
\begin{equation}\label{average}
 \frac1{a\eta R_i}
  \int_{B\cap\{a\eta R_i<D_i<2a\eta R_i\}}|DH_i-P_\rho|^3\,dX .
\end{equation}
Here the coarea factor is $|DD_i|=|DH_i-P_\rho|$. The integration set
lies in $\{0<H_i-U_0<3a\eta R_i\}$. Replacing $P_\rho$ in the integrand
by $DU_0$ changes \eqref{average} by at most
$12\|P_\rho-DU_0\|_{L^1(B)}/(a\eta R_i)=o(1)$ for this fixed packing.
By \eqref{gap} and the Jacobian of $T_i$, the resulting integral before
division is bounded by $C_b$ times the left side of \eqref{gapcost}
for $R=R_i$. Choose good levels costing at most twice their averages
and zero when the average is zero. Summing and using \eqref{missed}
now gives
\[
 \limsup_{\rho\downarrow0}\mu_W(B)
        \le 8a^2\zeta+C_b\eta(1+|\log\eta|).
\]
The old mass tends to $4a^2\omega_k>0$. For any $0<\theta<1$ first
choose $\zeta,\eta$ to make the last bound strictly smaller than
$\theta\,4a^2\omega_k$, then fix the packing and finally shrink $\rho$.
Undoing the scaling gives arbitrarily small balls on which the new
mass is at most $\theta$ times the old. This order of choices avoids
any uniform estimate as $a\downarrow0$.

\medskip
\noindent\emph{From one ball to the entire measure.}
If $\mu_w(U)=0$ take $z=w$. Otherwise take $\theta\mu_w(U)<\sigma/2$.
An open set $V\subset U$ of arbitrarily small volume carries all the
mass, since $J_P$ is countably rectifiable. Restrict the fine covering
just constructed to balls of radius at most $r_*$ with $\overline B\subset V$,
$5B\Subset U$ and null spheres. By \eqref{tangent} we may also require
$\mu_w(5B)\le2\cdot5^k\mu_w(B)$. A disjoint selection whose fivefold
dilates cover the centers captures at least $(2\cdot5^k)^{-1}$ of the
mass. Retain a finite subfamily capturing half this fraction and repeat
in the open complement of its closures. Null spheres give geometric
decay of the remainder. After finitely many rounds the missed mass is
below $\sigma/2$.

Make all the selected replacements. Agreement near each sphere leaves
no seam, and the changed set lies in a compact subset of $U$.
The total new mass is below $\sigma$. The $L^1$ change of gradient
is at most $2|V|$. Comparing both potentials with their common value
at a point of each sphere gives uniform error at most $4r_*$.
Choosing $2|V|+4r_*<\sigma$ proves \eqref{replace}.
\end{proof}

\section{Smoothing a unit gradient}\label{sec:smooth}

Fix a nonnegative even kernel $\psi\in C_c^\infty(B_1^d)$ of integral
one and put $\psi_\eps(x)=\eps^{-d}\psi(x/\eps)$. For $z$ as in
Lemma~\ref{lem:replacement} set $P=Dz$, $z_\eps=\psi_\eps*z$ and
$P_\eps=Dz_\eps$ wherever the convolution ball lies in $U$. For $h\in\R^d$
write $\Delta_{\eps h}P(x)=P(x-\eps h)-P(x)$. We have a.e.
\begin{equation}\label{kernel}
 e_\eps(z_\eps)(x)\le\frac C\eps\int_{B_1^d}
                             |\Delta_{\eps h}P(x)|^2\,dh .
\end{equation}
Indeed, differentiating the kernel against $P$, subtracting $P(x)$
and using Cauchy--Schwarz bounds the Hessian term by the right side
with constant $\|D\psi\|_2^2/2$. For the other term, $|P|=1$ gives
\[
 \begin{aligned}
  0\le 1-|P_\eps(x)|^2
     &=\int\psi(h)|P(x-\eps h)-P_\eps(x)|^2\,dh\\
     &\le\int\psi(h)|P(x-\eps h)-P(x)|^2\,dh .
 \end{aligned}
\]
This variance lies in $[0,1]$ and therefore bounds its own square.

\subsection{Directional increments}
For fixed $h$ and $0\le\varphi\in C_c(U)$,
\begin{equation}\label{direction}
 \lim_{\eps\downarrow0}\frac1\eps\int_U
         \varphi\,|\Delta_{\eps h}P|^2\,dx
   =\int_U\varphi\,|\nu_P\cdot h|\,d\mu_z .
\end{equation}
This is the localized $q=2$ case of Poliakovsky's directional formula
\cite[Proposition~2.4, (2.32)--(2.33)]{P18}. One takes direction $-h$
and approximates the test function by step functions on compact sets
whose boundaries are $|DP|$-null. We give a direct proof to record the
domination needed at the boundary.

Localize by a cutoff equal to one on a neighborhood of the working
compact set. On a line let $m$ be the signed derivative measure of one
scalar component $v$ of the localized field. For a signed shift $\eps b$,
write $I_s$ for the interval with endpoints $s,s+\eps b$. Expanding
the square of the increment and using Fubini gives
\[
 \frac1\eps\int\varphi(x)|v(x-\eps b)-v(x)|^2\,dx
  =\iint \left(\frac1\eps\int_{I_s\cap I_t}\varphi(x)\,dx\right)
              dm(s)\,dm(t).
\]
The parenthesis is bounded by $|b|\|\varphi\|_\infty$ and converges
to $\one_{\{s=t\}}|b|\varphi(s)$. Dominated convergence against
$|m|\otimes|m|$ leaves only the squares of the atoms of $m$, with
their net signed weights. Summing over components gives the squared
jump on the line.

For $h\ne0$, slice parallel to $h/|h|$ with $b=|h|$. The inequality
$|\Delta_{\eps h}P|^2\le2\|P\|_\infty|\Delta_{\eps h}P|$ bounds the
normalized integral on each line by $2\|P\|_\infty|h|\|\varphi\|_\infty$
times the variation on a fixed larger neighborhood in that line.
BV slicing gives an integrable majorant, and the area formula on $J_P$
contributes the projection factor $|\nu_P\cdot h|/|h|$. This proves
\eqref{direction}. Both sides vanish for $h=0$.

For a measurable $S$ write $S_\rho=\{x:\dist(x,S)<\rho\}$ in the next
estimate only. If $S_{3\eps/2}\Subset U$, integration of the unsigned
increments along lines gives
\begin{equation}\label{variation}
 \int_S|\Delta_{\eps h}P|\,dx\le
          \eps|h|\,|DP|(S_{3\eps/2})\qquad (|h|\le1).
\end{equation}
Each point of the sliced variation can occur in intervals starting in
$S$ for at most $\eps|h|$ of line length. All these intervals lie in
$S_{3\eps/2}$ since their lengths are at most $\eps$.
The estimate also holds for
interior neighborhoods by exhaustion, and uses only local BV regularity.

\subsection{An interior estimate}
For every compact $K\subset U$,
\begin{equation}\label{smooth}
          \limsup_{\eps\downarrow0}\int_K e_\eps(z_\eps)\,dx
                           \le C\mu_z(U).
\end{equation}
Take $0\le\varphi\le1$ compactly supported in $U$ and equal to one on
$K$. Integrate \eqref{kernel} and apply \eqref{direction}. The bound
\eqref{variation} on a fixed larger compact set justifies dominated
convergence in $h$. The resulting constant is the one from
\eqref{kernel} times $\int_{B_1^d}|h|\,dh$. The variation of $P$ enters
the domination for fixed $z$ and disappears from this constant.
No uniform bound on the variations of successive approximants is needed.

\section{Free recovery on a Lipschitz domain}\label{sec:free}

We first approximate any $u\in\K$ uniformly on $\overline\Omega$ by
piecewise affine eikonal potentials on neighborhoods of $\overline\Omega$.
The neighborhoods may shrink. This step matters in a nonconvex domain,
where a bound on the gradient gives only local control of the Euclidean
Lipschitz constant.

\subsection{Inward translations}
In finitely many boundary graph charts take constant unit vectors $e_i$
pointing vertically inward, with $e_i=0$ in the interior patches. Use a
smooth nonnegative partition $\varphi_i$ of unity on a neighborhood of
$\overline\Omega$, with supports compactly contained in the corresponding
charts or interior patches. For all sufficiently small $s>0$ put
\[
                       u_s(x)=\sum_i\varphi_i(x)u(x+s e_i).
\]
Only terms on the respective supports are used. This formula makes sense
in a $cs$-neighborhood of $\overline\Omega$. Indeed, if the boundary
graph has slope bounded by $L$, a vertical shift by $s$ dominates
the possible gap error $(1+L)cs$ for small fixed $c$.

The representative of $u$ is Lipschitz up to the boundary on each
smaller chart with a constant depending on the chart. To join two
nearby interior points above a graph, rise to the greater endpoint height
plus $L$ times their horizontal separation and arbitrarily small additional
clearance, move horizontally and then descend. This path stays in the
larger chart and its length is controlled by the distance between the
points. Apply the unit Lipschitz bound on interior balls along the path.
A finite cover gives boundedness and a uniform comparison of values at
nearby points, also when the translated points arise from different
charts. On overlaps the shifted values thus differ by $O(s)$.
Subtracting a common value in the sum containing $D\varphi_i$ gives
\[
        \|u_s-u\|_{L^\infty(\overline\Omega)}=O(s),\qquad
        |Du_s|\le1+Cs .
\]
Here the sum of the translated gradients with weights $\varphi_i$ has
norm at most one.

\subsection{Repairing the slopes on simplices}
Multiply $u_s$ by $(1-s)/(1+Cs)$ and mollify at a sufficiently small
scale inside a thinner neighborhood. Interpolate the smooth result
on a fine shape-regular simplicial grid. The slope error is bounded by
a mesh constant times the mesh size times the supremum Hessian norm.
Indeed, after subtracting the Taylor polynomial at one vertex, the
quadratic remainders at the other vertices are multiplied by the inverse
edge matrix, of order the inverse mesh size. We may therefore make the
slope error less than $s$ on finitely many complete simplices covering
a neighborhood of $\overline\Omega$. Their interpolant $l$ has $|Dl|<1$
and is uniformly close to $u$ on $\overline\Omega$.

On each simplex let $P=Dl$ and let $d_i$ be the affine inward distance
to the plane of face $i$, with $n_i=Dd_i$. Put
\[
 c_i=-P\cdot n_i+\sqrt{(P\cdot n_i)^2+1-|P|^2},\qquad
                   w=l+\min_i c_i d_i .
\]
The positive root of $|P+c_i n_i|=1$ satisfies $0<c_i\le2$.
The correction vanishes on the whole boundary of the simplex and is
bounded by twice its diameter. The pieces therefore agree across faces
and form a continuous eikonal potential. A finite subdivision gives a
piecewise constant gradient of finite variation.

\subsection{Passing to the diffuse energy}
Now let $u\in\E$. Choose these approximations on bounded open sets
$U_j\supset\overline\Omega$ contained in the simplicial constructions.
Apply Lemma~\ref{lem:replacement} with tolerances tending to zero.
The resulting $z_j$ converge uniformly to $u$ on $\overline\Omega$,
satisfy $|Dz_j|=1$ a.e. and have $\mu_{z_j}(U_j)\to0$.
Distributional convergence and boundedness imply
$Dz_j\rightharpoonup Du$ in $L^2(\Omega)$. Since both norms equal
$|\Omega|^{1/2}$, convergence is strong in $L^2$ and hence in $L^1$.
Each $Dz_j$ is BV on $\Omega$ by compact containment. As
$|[Dz_j]|^3\le2|[Dz_j]|^2$, this also proves the relaxation assertion
of Corollary~\ref{cor:top}, using strong closedness of $\E$.

For fixed $j$, \eqref{smooth} on $\overline\Omega$ bounds the energy
of $\psi_\eps*z_j$ in the limit, and the convolutions converge strongly
to $z_j$ in $W^{1,1}(\Omega)$. Choose $\eps_j\downarrow0$ with
$\eps_{j+1}<\eps_j/2$ so that for every $0<\eps\le\eps_j$ the
convolution is defined near $\overline\Omega$, its norm error is below
$1/j$ and its energy is at most $C\mu_{z_j}(U_j)+1/j$.
Use index $j$ on $(\eps_{j+1},\eps_j]$. This gives the upper bound for
the whole parameter family and proves the free part of
Theorem~\ref{thm:main}.

\begin{remark}[Other jump costs]
Ignat and Merlet \cite[Remark~3]{IM} discuss power costs in higher
dimensions. In fact the relaxation assertion of Corollary~\ref{cor:top}
holds with $t^3/6$ replaced by any bounded Borel function
$F:[0,2]\to[0,\infty)$ with $F(0)=0$ and $F(t)=o(t)$ at zero.
Keep the same BV domain. This includes every power $t^p$ with $p>1$.

To see this, use $A(t)=F(t)+t^2$ as the jump density throughout
Lemma~\ref{lem:replacement} for the piecewise affine seeds above.
Since $0<A(t)\le Ct$ for $t>0$, the mass is finite and its tangent
density in \eqref{tangent} is $A(2a)>0$. This follows by differentiation
of the weighted measure, without continuity of $F$. The missed mass
estimate \eqref{missed} changes by the same substitution.

For any $\tau>0$ we have $A(t)\le\tau t+C_\tau t^2$ on $[0,2]$.
Thus with $\ell=|DH_i-P_\rho|$ the coarea integrand in
\eqref{average} becomes $\ell A(\ell)\le\tau\ell^2+C_\tau\ell^3$.
Replace $P_\rho$ by $DU_0$ in these two powers at cost $o(1)$ for
fixed parameters and packing. For the quadratic term the Jacobian
cancels exactly. In the notation of \eqref{tilt}, taking the dot product of
$\mathcal B(Df)$ with $(b,0,\ldots,0,a\,\mathrm{sign}\,t)$ gives a.e.
\[
       |(DH-DU_0)\circ T|^2\det DT=a|Dg|^2 .
\]
Since $|Dg|^2|dt/ds|=2$ on either half in \eqref{gapcost}, the
integral of $|Dg|^2$ there is at most $C_k\eta R^{k+1}$.
After division by $a\eta R_i$ and summation, \eqref{gapcost}
for the cubic term thus gives a total joining cost at most
\[
 C_k\tau+C_{b,\tau}\eta(1+|\log\eta|)+o(1).
\]
Choose $\tau$ first for the given fold, then $\zeta,\eta$ and the
packing, and finally $\rho$. The same covering gives arbitrarily
small $A$-mass, and the convergence argument above is unchanged.
\end{remark}

\section{Admissibility of the exact clamp}\label{sec:lift}

The trace obstruction comes from the range of the second-order Sobolev
trace operator. On a bounded Lipschitz domain the normal traces of
$H^2(\Omega)\cap H^1_0(\Omega)$ are exactly the $g\in L^2(\partial\Omega)$
for which $g\nu\in H^{1/2}(\partial\Omega;\R^d)$
\cite[Theorem~6.1 and Lemma~6.3]{GM}, following \cite{MMS}. Taking
$g=-1$ gives the criterion for the traces. For the energy and for the
transition near the boundary we also need a lift with bounded gradient.
We give the construction in arbitrary boundary dimension, adapting
\cite[Section~26]{PW}.

\begin{proposition}[A bounded-gradient lift]\label{prop:lift}
If a $W^{2,2}$ function has the two prescribed traces then
$\nu\in H^{1/2}(\partial\Omega;\R^d)$. Conversely, under this condition
there is a function
\begin{equation}\label{lift}
 G\in W^{2,2}(\Omega)\cap W^{1,\infty}(\Omega),\qquad
               \Tr G=0,\qquad \Tr DG=-\nu .
\end{equation}
In particular the same function has finite clamped energy at every
positive parameter.
\end{proposition}

\begin{proof}
Work in graph coordinates $(s,y)\in\R^k\times\R$ with the domain above
$y=f(s)$ and $L=\operatorname{Lip} f$. For $v\in W^{2,2}$,
\[
 \partial_i\big(v(s,f(s))\big)=
        \Tr(\partial_i v)+(\partial_i f)\Tr(\partial_y v)
\]
in distributions on the base. This follows by extension and smooth
approximation in $W^{2,2}$ and continuity of the traces in $L^2$.
The bounded factor $\partial_i f$ is used only in $L^2$. Thus a zero
scalar trace forces every tangential component of $\Tr Dv$ to vanish.
The normal prescription gives $\Tr Dv=-\nu$, proving necessity by
the $W^{1,2}$ trace theorem.

Conversely, $\nu=(Df,-1)/\sqrt{1+|Df|^2}$ in graph coordinates.
Since $|\nu_d|$ is bounded below, $Df=-\nu'/\nu_d$ belongs to
$H^{1/2}$ on smaller bases by Lipschitz composition and the
bi-Lipschitz graph parametrization. Fix $A>2+2L$ and put
$h=A/\sqrt{1+|Df|^2}$, which has the same fractional regularity.
For a smooth even probability kernel $\varrho$ supported in $B_1^k$,
write $b_t(s)=\int\varrho(z)b(s-tz)\,dz$. For small $t>0$ set
\[
       X(s,t)=(s,f_t(s)+At),\qquad G_i(X(s,t))=t h_t(s).
\]
Translations stay in a slightly larger chart. As $|\partial_t f_t|\le L$,
the last diagonal entry of the triangular matrix $DX$ belongs to
$[A-L,A+L]$. Hence $X$ is bi-Lipschitz onto a strip covering a
relative neighborhood of the smaller boundary patch.

The first derivatives of $X$ and $t h_t$ are bounded. Their second
derivatives are bounded in square by a constant times
\[
     t^{-2}\int_{B_1^k}|b(s-tz)-b(s)|^2\,dz,
       \qquad b=Df\ \text{or}\ h,
\]
respectively. Indeed, a first derivative of $f_t$ averages $Df$ against
a fixed kernel, with factor $-z$ for the vertical derivative. A further
derivative gives $t^{-1}$ times a kernel of mean zero by integration
by parts. For $t h_t$ the second derivatives have the same cancellation
since constant data give an affine function. Cauchy--Schwarz gives the
displayed estimate. Substitution of $w=tz$ in its integral in $s,t$
leads to the kernel
\[
       \int_{|w|}^{\infty} t^{-k-2}\,dt=\frac{|w|^{-k-1}}{k+1},
\]
which gives precisely a local $H^{1/2}$ bound. Differentiating
$G_i\circ X=t h_t$ twice and using boundedness of $(DX)^{-1}$ and
$DG_i$ gives
\[
       |D^2G_i|\circ X\le C\big(|D^2(t h_t)|+|D^2X|\big).
\]
The right side is square integrable. Interior smoothness and change
of variables prove the required Sobolev regularity.

At Lebesgue points of $Df$ and $h$ the differentials of the last
coordinate of $X$ and of $t h_t$ tend to $(Df,A)$ and $(0,h)$.
Here evenness gives $\partial_t f_t\to0$, and the kernels for
$tD_s h_t$ and $t\partial_t h_t$ have zero mean. Bounded convergence
in the flattened strip identifies the traces. The scalar trace
vanishes and the physical gradient trace is
$h(-Df,1)/A=-\nu$. Glue the finitely many lifts by a smooth
partition near the boundary and a cutoff into the interior. Derivatives
of the partition multiply scalar traces equal to zero, giving
\eqref{lift}.
\end{proof}

The cube illustrates the obstruction. Near a common edge of two faces,
let $s,t$ be transverse distances to the edge and $y,z\in\R^{d-2}$
the parallel coordinates. The squared normal difference is two.
Restrict $y$ to a compact subpatch of positive measure and $|z-y|<s+t$.
The integral in $z$ of the trace kernel $|x-x'|^{-d}$ is at least
$c(s+t)^{-2}$. On every sufficiently small dyadic block $r<s,t<2r$
the integral of $(s+t)^{-2}$ equals $\log(9/8)$. Summing the disjoint
blocks shows that the clamp is impossible even though the distance
has zero free cost.

\section{Distance estimates at a Lipschitz boundary}\label{sec:collar}

Assume from now through Section~\ref{sec:clamp} that
$\nu\in H^{1/2}(\partial\Omega;\R^d)$. Put
$\delta(x)=\dist(x,\partial\Omega)$ and $Q=D\delta$ in $\Omega$.
A nearest boundary point gives an upper touching distance cone, so
$|Q|=1$ a.e. On a ball where $\delta\ge cr>0$ all such cones have
Hessian bounded above by $(cr)^{-1}I$. Subtracting a common quadratic
makes their infimum concave. Thus $\delta$ is locally semiconcave and
$Q\in\BV_{\loc}$.

A constant bound per strip is not summable. We estimate one factor of
each squared difference by oscillation about a plane, replacing the
planar entropies of \cite[Section~33]{PW}.

\begin{lemma}[Dyadic strips]\label{lem:strip}
Let $S_r=\{x\in\Omega:r\le\delta(x)<2r\}$ and
$\beta=1/(2(k+2))$. Then $\mu_\delta(\Omega)<\infty$ and for
all sufficiently small $r$, all
$0<\eps\le r/3$ and all $|h|\le1$,
\begin{equation}\label{strips}
       \mu_\delta(S_r)\le C r^\beta,\qquad
       \frac1\eps\int_{S_r}|\Delta_{\eps h}Q|^2\,dx\le C r^\beta .
\end{equation}
\end{lemma}

\begin{proof}
\emph{Oscillation on a column.}
Fix smaller boundary charts with positive margins in the original
charts. For small $r$ they cover $S_r$. In a graph chart the vertical
gap $t$ above $f$ satisfies
$t/\sqrt{1+L^2}\le\delta\le t$ in the thin strip. Indeed the nearest
point is in the chart by the margins, and the lower estimate follows
by resolving the displacement into horizontal and vertical parts.

Cover the horizontal projection by grid cubes $C$ of side $r$.
Write $V_C$ for the points of $S_r$ in this smaller chart over $C$.
On the $r/2$-neighborhood of $V_C$ one has
$r/2\le\delta\le5r/2$ and the vertical gap is at most $C_L r$.
The column and its enlargement have diameter $O_L(r)$. Choose a fixed
concentric dilation $C^*$ large enough to include the base coordinates
of all nearest points and of any plane projection at distance at most
the vertical gap plus $r/8$. The dilation depends only on the chart.
For small $r$ the enlarged cubes remain in the larger base and have
bounded overlap.

Let $m_C=\avg_{C^*}Df$ and
$\theta_C^2=\avg_{C^*}|Df-m_C|^2$, where $\avg$ denotes the integral
divided by volume. Take the affine function $\ell$ of slope $m_C$
with $\avg_{C^*}(f-\ell)=0$. Then
\begin{equation}\label{flatness}
 E_C:=\|f-\ell\|_{L^\infty(C^*)}\le C_L r\,\theta_C^{2/(k+2)} .
\end{equation}
Indeed Poincar\'e bounds the mean square by $C_L r^2\theta_C^2$.
If $E_C=Mr$, the mean-zero condition and the $2L$-Lipschitz bound on
$f-\ell$ bound $M$ in advance. The absolute deviation is at least
$Mr/2$ on a fraction at least $c_L M^k$ of the cube, even if a maximum
occurs at a corner. This yields $M^{k+2}\le C_L\theta_C^2$.
The case $L=0$ is immediate.

Put $N_C=(-m_C,1)/\sqrt{1+|m_C|^2}$. At each differentiability point
$X$ of $\delta$ in the enlarged column we claim
\begin{equation}\label{normal}
                |Q(X)-N_C|\le C_L\theta_C^{1/(k+2)} .
\end{equation}
For $\theta_C$ above a fixed small threshold this follows from the
bound two. Otherwise \eqref{flatness} gives $E_C<r/8$. The signed
normal height $h_0$ above the plane of $\ell$ is positive because
the vertical gap to the graph is at least $r/2$. Its orthogonal
projection is within the range used to choose $C^*$. The graph point
over that projection gives $\delta(X)\le h_0+E_C$. For a true nearest
point $Y$ we have $(X-Y)\cdot N_C\ge h_0-E_C$ and
$Q(X)=(X-Y)/\delta(X)$. Hence
\[
 |Q(X)-N_C|^2=2(1-Q(X)\cdot N_C)
              \le 4E_C/\delta(X)\le8E_C/r .
\]
This proves \eqref{normal}. Since the estimate holds in a neighborhood
of $V_C$, it also controls both approximate traces on the column,
including at its artificial edges.

\medskip
\noindent\emph{Variation and summation.}
The variation of $Q$ on the $r/2$-neighborhood of $V_C$ is at most
$C_Lr^k$. Cover this neighborhood by a bounded number of balls of
radius $r/16$ centered in it. On each doubled ball $\delta\ge r/4$
and the matrix measure
$M=(C_L/r)I\,dx-D^2\delta$ is positive semidefinite. Its variation
is bounded by its trace. For a smooth nonnegative cutoff $\xi$ equal
to one on the smaller ball and supported in the double, with
$|D\xi|\le C/r$, we obtain
\[
 \int \xi\,d\operatorname{tr}M
   =\frac{d C_L}{r}\int\xi\,dx+\int Q\cdot D\xi\,dx
   \le C_Lr^{d-1}.
\]
Adding back the scalar matrix proves the variation bound.

For a jump in $V_C$ use \eqref{normal} on one factor of $|[Q]|^2$
and bound the integral of the other by the variation. For an increment
starting in $V_C$ the translated point lies in the enlarged column.
Use the same oscillation bound and then \eqref{variation}, observing
that $3\eps/2\le r/2$. In particular no jump of a field restricted to
the column is introduced. Either left side of \eqref{strips} is bounded
in the chart by $C_L\sum_C r^k\theta_C^{1/(k+2)}$.

For $B=C^*$ the variance identity gives
\[
 r^k\theta_C^2
 =\frac{r^k}{2|B|^2}\iint_{B\times B}|Df(s)-Df(y)|^2\,ds\,dy .
\]
Since $|s-y|\le C_Lr$ on this product and the enlarged cubes have
bounded overlap, we get
\begin{equation}\label{variance}
 \sum_C r^k\theta_C^2
 \le C_Lr\sum_C\iint_{C^*\times C^*}
       \frac{|Df(s)-Df(y)|^2}{|s-y|^{k+1}}\,ds\,dy
 \le C_Lr [Df]_{H^{1/2}}^2 .
\end{equation}
The seminorm is on the larger chart base. Now $\sum_C r^k\le C_L$,
and H\"older's inequality gives
\[
 \sum_C r^k\theta_C^{1/(k+2)}
 \le\left(\sum_C r^k\right)^{1-\beta}
    \left(\sum_C r^k\theta_C^2\right)^\beta\le C r^\beta .
\]
Sum over the finite chart cover. Since $\beta>0$, dyadic summation
and interior local BV give finiteness of $\mu_\delta(\Omega)$.
We did not need a global bound for $|DQ|(\Omega)$.
\end{proof}

\begin{lemma}[Matching the lift]\label{lem:match}
For every fixed $M>0$, the lift in \eqref{lift} satisfies
\begin{equation}\label{match}
 \int_{\{\delta<M\eps\}}|Q-DG|^2\,dx=o(\eps),\qquad
 \int_{\{\delta<M\eps\}}|\delta-G|^2\,dx=o(\eps^3).
\end{equation}
\end{lemma}

\begin{proof}
Use a smaller chart and $X=(s,f(s)+t)$ with $0<t<C_M\eps$.
At almost every base point $s$, the graph is differentiable and
its deviation from the tangent plane on a base ball of radius $O_L(t)$
is uniformly $o(t)$. Applying the projection comparison used in
\eqref{normal} with this plane and $\delta(X)\ge c_Lt$ shows that
$Q(X)\to-\nu(s)$ as $t\downarrow0$ through differentiability points
of $\delta$. By Fubini these have full measure in $t$ for almost every
$s$. The flattened $DG$ is $W^{1,2}$ and has the same trace by
absolute continuity on almost every vertical segment.
The mean in $0<t<C_M\eps$ of the squared difference tends to zero
for almost every $s$. Bounded convergence in $s$ gives the first
estimate on entire vertical strips. Both scalar traces vanish.
Integrating the vertical derivative of $\delta-G$ and using
Cauchy--Schwarz costs at most $(C_M\eps)^2$ in the squared integral.
This gives the second estimate. Comparability of vertical height
and distance and the finite cover give \eqref{match}.
\end{proof}

\section{Recovery with both traces prescribed}\label{sec:clamp}

We separate two tasks. First construct a sharp eikonal approximation
that equals the distance in some collar and has small squared jump
mass. Then smooth that particular approximation, retaining the exact
boundary data throughout the final transition.

\subsection{An exact distance collar}
Let $u\in\E_0$. The distributional gradient of its zero extension is
the zero extension of $Du$ since the scalar trace vanishes. The extension
has a globally $1$-Lipschitz representative, as is seen by convolution.
In particular $-\delta\le u\le\delta$. For $h>0$ take a finite
$h$-net of sites $x_i\in\Omega$ and put
\begin{equation}\label{net}
 w_h(x)=\min\left\{\delta(x),\ \min_i\big(u(x_i)+h+|x-x_i|\big)\right\}.
\end{equation}
Each site cone is at least $u(x)+h$ and a site within distance $h$ gives
at most $u(x)+3h$. Thus $u\le w_h\le u+3h$. Where $\delta<h/2$,
we have $u+h\ge h-\delta>\delta$, so $w_h=\delta$. The minimum is
eikonal a.e. by locality of the gradient on coincidence sets.
These arguments also work for $u\in\K_0$.

The new wall can be large. For $u=-\delta$ on $B_1$, include the center
among the sites. Its cone gives $h-\delta$ everywhere, so the minimum
is exactly $\min(\delta,h-\delta)$. For $0<h<2$ this produces a full
reversal on $\{\delta=h/2\}$. We need to remove the wall without
destroying the agreement closer to the boundary.

Away from the sites the minimum is locally semiconcave and satisfies
the matrix inequality
\[
      D^2w_h\le C\left(\delta^{-1}+\sum_i|x-x_i|^{-1}\right)I\,dx .
\]
Indeed on sufficiently small balls the distances are comparable to
their values at the center. Subtract a common quadratic upper bound
from the cones and the distance, and use concavity of the minimum.
The density on the right is locally integrable. Cut off balls of radius
$r$ around the sites, using cutoffs equal to one beyond $2r$.
Differentiating these cutoffs against the bounded gradient costs
$O_h(r^{d-1})$, so the inequality extends across the sites. Subtracting
the Hessian from the right side gives a positive matrix distribution.
Testing on constant vectors and polarizing shows that it is a locally
finite matrix measure. Thus $Dw_h\in\BV_{\loc}$.

On $\{\delta\ge h/4\}$ local BV suffices by compactness. Near the
boundary Lemma~\ref{lem:strip} applies because $w_h=\delta$.
Hence $\mu_{w_h}(\Omega)<\infty$. Apply Lemma~\ref{lem:replacement}
with $U=\Omega$ and $\sigma=h$. The modification is compactly supported
in $\Omega$, so for some $r_h>0$ we obtain
\begin{equation}\label{sharp}
 \begin{gathered}
 z_h=\delta\ \text{on }\{\delta<r_h\},\qquad
 \mu_{z_h}(\Omega)<h,\qquad |Dz_h|=1\ \text{a.e.},\\
 z_h\to u\quad\text{uniformly and strongly in }W^{1,1}(\Omega).
 \end{gathered}
\end{equation}
The uniform error is at most $4h$. Strong convergence of gradients
for $u\in\E_0$ follows by equality of norms as in Section~\ref{sec:free}.
There is no required comparison between $r_h$ and $h$.

\subsection{Smoothing a fixed approximation}
Write $z=z_h$ and let $z_\eps=\psi_\eps*z$ in the interior. Use the
same type of interpolation with the fixed lift as in
\cite[Section~34]{PW}. Define
\[
 \chi_\eps=\psi_\eps*\one_{\{x\in\Omega:\delta(x)>6\eps\}},\qquad
 v_\eps=G+\chi_\eps(z_\eps-G).
\]
The indicator is zero outside $\Omega$. Since $\delta$ is $1$-Lipschitz,
$\chi_\eps=0$ through distance $5\eps$ and $\chi_\eps=1$ from $7\eps$
onward. Its derivatives of orders $j=1,2$ are bounded by $C\eps^{-j}$.
The product is defined on an interior neighborhood of its support and
is extended by zero near the boundary. Thus $v_\eps\in W^{2,2}$ with
the two traces of $G$. Take $8\eps<r_h$. On the transition
$T_\eps=\{5\eps<\delta<7\eps\}$ every convolution sees only the distance.

We claim
\begin{equation}\label{transition}
 \begin{aligned}
 \int_{T_\eps}|Dz_\eps-DG|^2\,dx &=o(\eps),\\
 \int_{T_\eps}|z_\eps-G|^2\,dx &=o(\eps^3),\\
 \eps\int_{T_\eps}|D^2z_\eps|^2\,dx &=o(1).
 \end{aligned}
\end{equation}
For the first two estimates write
\[
 z_\eps-G=\psi_\eps*(\delta-G)+(\psi_\eps*G-G).
\]
Jensen's inequality and \eqref{match} on the enlarged strip control the
first term and its gradient. For the second, first-order translation
of $DG$ and Taylor's formula for $G$ along the interior segments give
squared $L^2$ errors bounded by $C\eps^2\|D^2G\|_2^2$ for gradients
and $C\eps^4\|D^2G\|_2^2$ for values. The first moment vanishes by
evenness. For the last line of \eqref{transition} differentiate the
kernel once against $Q-DG$. Its scaled squared integral is bounded by
$C\eps^{-1}\int_{\{\delta<8\eps\}}|Q-DG|^2\,dx=o(1)$. Convolving
$D^2G$ contributes at most $C\eps\|D^2G\|_2^2$.

The two cross terms with $D\chi_\eps$ and the term with $D^2\chi_\eps$
in the scaled squared Hessian integral together cost at most
\[
 C\eps^{-1}\int_{T_\eps}|Dz_\eps-DG|^2\,dx+
 C\eps^{-3}\int_{T_\eps}|z_\eps-G|^2\,dx=o(1).
\]
Also $G=O(\delta)$ by the vanishing trace and the gradient bound in
graph charts, while $z_\eps=O(\eps)$ on $T_\eps$. Thus $Dv_\eps$
is uniformly bounded on $\{\delta<7\eps\}$, including the term
$(z_\eps-G)D\chi_\eps$. By \eqref{match} and \eqref{transition},
\[
 \int_{\{\delta<7\eps\}}|Dv_\eps-Q|^2\,dx=o(\eps),
\]
since the squared cutoff contribution is bounded by
$C\eps^{-2}o(\eps^3)$. As $|Q|=1$, the inequality
$(1-|Dv_\eps|^2)^2\le(1+|Dv_\eps|)^2|Dv_\eps-Q|^2$ gives vanishing
well energy there. The scaled Hessian of $G$ itself costs $O(\eps)$.
The entire inner strip therefore costs $o(1)$, and the gradients are
bounded for every fixed parameter in every dimension.

\subsection{Summing the strips}
Fix $0<r_0<r_h/4$ small enough for Lemma~\ref{lem:strip}. Cover
$7\eps\le\delta<r_0$ by the strips with $r=7\eps\,2^j<r_0$,
$j\ge0$. On each, $\eps\le r/4$ and $2r+\eps<r_h$, including on the
last strip. Equations \eqref{kernel} and \eqref{strips} bound the sum
of the energies by
\[
                C\sum_r r^\beta\le C r_0^\beta/(1-2^{-\beta}).
\]
On the compact set $\{\delta\ge r_0\}$ use \eqref{smooth}. Any overlap
with the last strip only enlarges the upper bound. First send
$\eps\downarrow0$ and then $r_0\downarrow0$ to obtain
\begin{equation}\label{clampcost}
          \limsup_{\eps\downarrow0} I_\eps^D(v_\eps)\le C\mu_z(\Omega).
\end{equation}
Local convolution and the uniform bounds on values and gradients near
the boundary give $v_\eps\to z$ strongly in $W^{1,1}$. Finally choose
$h_j\downarrow0$ and decreasing thresholds as in Section~\ref{sec:free}.
For each fixed $j$ require $8\eps<r_{h_j}$, approximation error below
$1/j$ relative to $z_{h_j}$ and energy at most $Ch_j+1/j$ throughout
the corresponding parameter interval. Equations \eqref{sharp}
and \eqref{clampcost} give clamped recovery. This completes the proof
of Theorem~\ref{thm:main}.

\section{State entropies and folds}\label{sec:entropy}

A state entropy is a map $\Phi\in C^1(\Sp^{d-1};\R^d)$ such that
$\Div\Phi(Dv)=0$ for every smooth local solution of $|Dv|=1$.
Ignat and Merlet \cite[Remark~3]{IM} recorded the triviality of this
class in dimension three. See also Ignat \cite[Remark~10 and Lemma~1]{I}
for the associated conservation law. In all dimensions considered here
the classification follows from classical infinitesimal rigidity of
the round sphere \cite[Section~7, pp.~56--57]{GR}. We give a second derivation
because it explains why estimates based only on state fluxes cannot
detect a wall in this problem.

\begin{proposition}[State fluxes]\label{prop:flux}
For $d\ge3$ the state entropies are exactly the restrictions
\begin{equation}\label{rigid}
                \Phi(p)=c+Ap,\qquad c\in\R^d,\quad A^T=-A .
\end{equation}
Their affine extensions have zero distributional divergence on every
gradient.
\end{proposition}

\begin{proof}
For unit $h\perp p$, with $p\in\Sp^{d-1}$, take
$v(x)=\sqrt{(1+x\cdot p)^2+(x\cdot h)^2}$ near zero. It is smooth
and eikonal there with $Dv(0)=p$ and $D^2v(0)=h\otimes h$. Hence
by homogeneity
\begin{equation}\label{jet}
                h\cdot D\Phi(p)h=0\qquad(h\perp p).
\end{equation}
Polarization makes the tangential block skew-symmetric. This is the
infinitesimal isometry equation for the sphere inclusion. To apply
the smooth rigidity theorem of Goldstein and Ryan \cite[Section~7]{GR}
to $C^1$ data, average $R^{-1}\Phi(Rp)$ against smooth approximate
identities on $\mathrm{SO}(d)$. Each average is smooth and satisfies
the same linear rotation-invariant equation. The space in \eqref{rigid}
is finite dimensional and closed under uniform convergence.

Here is the argument using Lemma~\ref{lem:replacement} instead.
Extend the flux by radial projection with a cutoff near zero. For a
locally BV eikonal gradient $P=Dw$, the diffuse part of $DP$ has
symmetric matrix density relative to its variation. By the BV chain
rule applied to $|P|^2$, that density annihilates the precise value
of $P$, which is a unit vector there. In a frame ending in this vector
the last row and column vanish. Contraction with the skew tangential
block from \eqref{jet} gives zero, including on the Cantor part.

For $p,q\in\Sp^{d-1}$ we also have
\begin{equation}\label{chord}
          |(\Phi(p)-\Phi(q))\cdot(p-q)|\le C_\Phi|p-q|^3 .
\end{equation}
For distinct points let $\gamma$ be a shortest unit-speed great-circle
arc from $q$ to $p$ of length $\ell\le(\pi/2)|p-q|$. At each $s$,
\[
 \big|p-q-\ell\gamma'(s)\big|
 \le\int_0^\ell |\gamma'(v)-\gamma'(s)|\,dv
 \le\int_0^\ell |v-s|\,dv\le\ell^2/2 .
\]
Integrate $D\Phi(\gamma)\gamma'$ against the chord, subtracting
$\ell\gamma'(s)$ in the dot product by \eqref{jet}. This proves
\eqref{chord}, also for antipodes. Since the jump normal is parallel
to $p-q$, division by $|p-q|$ gives
$|\Div\Phi(P)|\le C_\Phi\mu_w$ as measures.

Apply Lemma~\ref{lem:replacement} to
$w(x)=\max(p\cdot x,q\cdot x)$ on a ball centered at zero. The new
fluxes converge to $\Phi(Dw)$ in $L^1$, and their divergences tend
to zero. Computing the divergence of the limiting two-valued flux
yields the exact identity
\[
                   (\Phi(p)-\Phi(q))\cdot(p-q)=0 .
\]
Interpolate $\Phi$ by $c+Ap$ at $d+1$ affinely independent points
of the sphere. For the edge basis $v_i$ at one vertex, the quadratic
form $v\mapsto v\cdot Av$ vanishes on $v_i$ and $v_i-v_j$, so
polarization gives $A^T=-A$. Subtract this affine map. At any further
point the residual is orthogonal to each chord to a vertex. Differences
of these chords span $\R^d$, so the residual is zero. Conversely,
distributional mixed derivatives commute, which proves the assertion
for all affine fields in \eqref{rigid}.
\end{proof}

\subsection{Continuous fluxes and the scope of the conclusion}
Let $\Phi:\Sp^{d-1}\to\R^d$ be continuous and take $\Omega=B$,
a ball centered at zero. Suppose that for every $u\in\E$ and
every sequence $v_\eps\to u$ strongly
in $W^{1,1}(B)$ one has, for every $\varphi\in C_c^\infty(B)$,
\[
 |\langle\Div\Phi(Du),\varphi\rangle|
   \le C\|\varphi\|_\infty\liminf_{\eps\downarrow0} I_\eps(v_\eps).
\]
The divergence here is the distribution of the \emph{limiting} flux.
Free recovery of each two-plane maximum gives the same exact chord
identity, hence \eqref{rigid} without any differentiability assumption.
If the estimate is imposed on the diffuse fluxes themselves, take
a continuous extension $\widetilde\Phi$ to the closed unit ball and
assume, for instance, the bound
$|\langle\Div\widetilde\Phi(Dv_\eps),\varphi\rangle|\le
C\|\varphi\|_\infty I_\eps(v_\eps)$ for $|Dv_\eps|\le1$.
The free recoveries in Section~\ref{sec:free} satisfy this gradient
constraint by positivity of the convolution kernel. Their fluxes
converge in $L^1$, and the same conclusion holds on the sphere.
This argument concerns state fluxes at the present scaling.

For a polynomial flux the ambiguity off the sphere is exactly
$(|p|^2-1)R(p)$ with a vector polynomial $R$. Divide each component
by the monic quadratic in $p_d$. The remainder is linear in $p_d$,
and evaluation at both roots over the open unit $(d-1)$-ball makes
both coefficients vanish. No bound on the extension away from the
sphere follows from this identity. Thus a basis of polynomial restrictions
satisfying \eqref{jet} consists of $e_i$ and $p_j e_i-p_i e_j$ for $i<j$.

\subsection{Why planar slices do not give a lower bound}
For example, the flux $(p_1^3,-p_2^3,0)$ satisfies \eqref{jet}
for planar states and planar tangents. At $p=(3,0,4)/5$ and
$h=(4,0,-3)/5$ its residual is
$3(p_1^2h_1^2-p_2^2h_2^2)=432/625$.
There is also a scale obstruction. Writing $P=(P_\parallel,P_\perp)$
with two coordinates in $P_\parallel$, we have
\[
        1-|P_\parallel|^2=1-|P|^2+|P_\perp|^2.
\]
Strong convergence of $P_\perp$ to zero gives no $o(\eps)$ bound
on $\int|P_\perp|^4$. The affine potentials with slope
$\sqrt{1-\eps^{1/4}}\,e_1+\eps^{1/8}e_3$ have zero full energy,
yet their projected well density is $\tfrac12\eps^{-1/2}$.

The structural theory of De Lellis and Otto \cite{DLO} and the
zero-state results of Jabin, Otto and Perthame \cite{JOP} concern
two-dimensional fields. In higher dimensions the kinetic equation
of Bochard and Ignat \cite[Theorem~8]{BI} is an additional
selection principle. On a connected open set it forces a nonconstant
unit field to be a translated signed vortex. A fold has zero limiting
energy here and fails that conclusion. The scalar problem in $d$ space
dimensions also differs from a spin with three components on a planar
base.

\section{Points, lines and rings}\label{sec:examples}

The following calculations illustrate the effect of codimension.
Each gives a free recovery without the interior replacement lemma.

\subsection{A point}
For $u(x)=|x|$ and $\widehat x=x/|x|$ the Hessian off zero is
$(I-\widehat x\otimes\widehat x)/|x|$. Its squared norm is
$(d-1)/|x|^2$ and excision of a ball of radius $r$ gives a boundary
error $O(r^{d-1})$, so there is no point mass. For $d\ge3$ the constant
sequence on $B_1$ gives
\[
 I_\eps(u)=\frac{(d-1)|\Sp^{d-1}|}{2}\eps\int_0^1r^{d-3}\,dr
     =\frac{(d-1)|\Sp^{d-1}|}{2(d-2)}\,\eps .
\]
This is $4\pi\eps$ for $d=3$. In the plane the unmodified integral
diverges logarithmically, but the transverse regularization below
still gives zero limiting cost.

\subsection{A straight line in three dimensions}
For transverse radius $\rho$ use the profile
\[
 H_\eps(\rho)=
 \begin{cases}
 (\rho^2+\eps^2)/(2\eps),&\rho<\eps,\\
 \rho,&\rho\ge\eps .
 \end{cases}
\]
The values and first derivatives match at $\eps$, giving a $W^{2,2}$
potential on a bounded cylinder. The change of gradient is bounded
and confined to a shrinking core, so convergence is strong in $W^{1,1}$.
Inside the core the two transverse Hessian eigenvalues are $1/\eps$.
Outside, the only nonzero one is $1/\rho$. The energy per unit length
on a cylinder of radius $R>\eps$ is therefore
\[
 \pi\eps\left(\log(R/\eps)+2\int_0^1 s\,ds+
                         \int_0^1 s(1-s^2)^2\,ds\right)
       =\pi\eps\left(\log(R/\eps)+\frac76\right).
\]

\subsection{A circular ring}
Consider distance to a circle of radius $R$ in $\R^3$, with no
circulation imposed. Write $s=\sqrt{x_1^2+x_2^2}$ and
$\rho=\sqrt{(s-R)^2+x_3^2}$. In the tube $0<\rho<R/2$ the two
meridional eigenvalues of $D^2\rho$ are $0,1/\rho$. The azimuthal
one is $(s-R)/(s\rho)$, of magnitude at most $2/R$. This bound
persists for the azimuthal eigenvalue after composition with $H_\eps$.
The volume element $s\rho\,d\rho\,d\theta\,d\varphi$ then gives energy
$O_R(\eps(1+|\log\eps|))$ in the tube.

There is also a singularity along the axis $s=0$. Away from the
ring and axis the Hessian is bounded in norm by $C(1/\rho+1/s)$,
which is locally integrable. Excision around both curves gives no
singular derivative because the gradient is bounded and the areas of
the excision surfaces tend to zero locally. Thus $D\rho\in W^{1,1}_{\loc}$
on all of $\R^3$ and $\mu_\rho=0$. Applying \eqref{smooth} on a larger
neighborhood gives zero cost by convolution on any bounded domain,
including one meeting the axis.

\section{Convergence of the potentials}\label{sec:topology}

The eikonal constraint survives strong convergence of gradients.
If only the potentials converge strongly, rapidly varying unit gradients
can have a weak limit inside the unit ball. The two sharp approximations
in Sections~\ref{sec:free} and~\ref{sec:clamp} realize every such limit
compatible with the scalar boundary condition.

\begin{proof}[Proof of the remaining assertions of Corollary~\ref{cor:top}]
Suppose $v_\eps\to u$ in $L^1(\Omega)$ with $I_\eps(v_\eps)\le M$.
Since $|p|^4\le2(1-|p|^2)^2+2$, the gradients are bounded in $L^4$.
The component means are bounded by scalar convergence, so Poincar\'e's
inequality, applied first to truncations if necessary, gives a weakly
convergent subsequence in $W^{1,4}$. The limit is $u$, and zero scalar
trace persists in the clamped case. Let $\Pi$ be projection onto the
closed unit ball. Then
\[
 \int_\Omega |Dv_\eps-\Pi(Dv_\eps)|^2\,dx
 \le\int_\Omega(1-|Dv_\eps|^2)^2\,dx\le2M\eps .
\]
Convexity and weak closedness of the pointwise ball constraint in
$L^2$ imply $|Du|\le1$ a.e. This proves the lower bounds.

Conversely, the simplices in Section~\ref{sec:free} approximate any
$u\in\K$ uniformly by members of $\E$. In the clamped case
\eqref{net} does the same for $u\in\K_0$ with approximants in
$\E_0$. Apply Theorem~\ref{thm:main} to each fixed eikonal approximation
in the admissible cases and choose decreasing parameter thresholds to
make the $L^1$ error and energy tend to zero. The empty clamped class
remains empty in either topology.

In particular $u=0$ has a recovery family with vanishing energy in the
topology of the potentials. On a nonempty domain any strongly convergent
$L^1$ subsequence of gradients would have limit zero by distributional
convergence. This contradicts the unit length forced by the strong
$W^{1,1}$ lower bound. The clamped example again presupposes
$\nu\in H^{1/2}$.
\end{proof}

\section*{Scope of the computations}
The companion program \texttt{verify.py} uses rational arithmetic.
For degree at most three on $\Sp^2$, reduction of $p_3^2$ leaves
ten monomials without $p_3$ and six linear in $p_3$. On the resulting
48 vector coefficients the sampled constraints \eqref{jet} have
rank seven for the planar seed and rank 42 after transverse tests.
The three constant and three skew fields lie in the kernel, accounting
for all six remaining dimensions. This gives an independent finite check
of the cubic restriction and of the residual $432/625$.
The program also checks the graph and coarea identities in a fixed
radial direction for eleven tilts, each with $s=1/25$ and
fourteen radial samples $q=j/25$, $1\le j\le14$
(154 tests, including the limiting rims). It tests selected radial
and simplex identities, the core integrals and the exponents in the
strip and cutoff estimates.

\begingroup
\hyphenpenalty=10000
\subsection*{Formalization}
On bounded open sets, Lean 4 proves the liminf constraints $|Du|=1$
in strong $W^{1,1}$ and $|Du|\le1$ in strong $L^1$ of potentials.
The scalar clamp is expressed by zero extension. Given the Green
identity and normal data, Lean derives the vector trace $-\nu$.
It also proves the one-dimensional minimum and the rank and kernel
of the reduced cubic system.
The 37 modules contain 250 theorems and lemmas, and the recorded kernel
check covered 53,652 declarations (including dependencies) using only
Lean's standard axioms.

The full $\Gamma$-limits are conditional in Lean. The geometric
approximations and local smoothing bounds remain analytic inputs,
as does the fractional trace theorem for the clamp. The translation
criterion uses strips starting at $r\ge7\eps/2$ below a fixed collar
radius. Lemma~\ref{lem:strip} covers these since $3\eps\le r$.
The extension to general jump costs in Section~\ref{sec:free} is analytic.

\section*{Author contributions and use of AI}
Peiwei Wu and Qian Peng conceived the research program, shaped the mathematical framework and proof strategy, reviewed the manuscript, and take full responsibility for its content. AI assistants (Antigravity and Codex) contributed to proof exploration, verification scripting, Lean 4 formalization, and manuscript preparation and editing.

\endgroup

\end{document}